\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=32mm,a4paper]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,pdfauthor={},pdftitle={Regular supports of characteristic series over rings and semirings}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Reg}{\mathsf{Reg}}
\newcommand{\N}{\mathbb N}
\begin{document}
\title[Regular supports of characteristic series]{Regular supports of characteristic series over rings and semirings}
\date{12 December 2026}
\begin{abstract}
When a weighted automaton returns only zero and one, must a finite automaton recognize its support?
Over a nonzero unital ring this holds for all such automata exactly when the ring satisfies the rank condition.
In that case a representation of dimension $d$ has at most $2^d$ distinct left quotients of its support, and the bound is sharp on two letters.
If the rank condition fails, a single fixed language witnesses failure.
For arbitrary unital semirings we characterize the same regularity property by excluding one countable semigroup from specified ideals of finitely generated matrix monoids.
Its multiplication tests inequality of two indices.
\end{abstract}
\maketitle

\section{How much memory can a binary answer hide?}

A row of $d$ bits can remember a subset of a $d$-element set.
A row of $d$ elements of an infinite ring can assume infinitely many values.
Suppose that the only question we may ask of the row, after any further input, always has answer zero or one.
Can this extra storage still be detected?
Over a ring, either $d$ bits suffice to predict all future answers, or some fixed finite dimension suffices to compare two unbounded counters exactly.

Throughout, a semiring $S$ has a multiplicative identity, commutative addition and absorbing zero. Multiplication need not commute.
Unless stated otherwise $0\ne1$.
A representation of dimension $d\ge1$ on a finite alphabet $A$ consists of a row $\lambda$, a matrix $A_a\in\Mat_d(S)$ for each letter and a column $\gamma$, of compatible sizes.
It recognizes the series
\[
 f(w)=\lambda A_{a_1}\cdots A_{a_n}\gamma,\qquad w=a_1\cdots a_n,
\]
with $A_\eps=I_d$. Expanding the product sums the weights of the paths of a weighted automaton in reading order, including the initial and final weights, using the linear representation of Sch\"utzenberger~\cite{Sch} as presented in~\cite[Definition 3.1 and Theorem 3.2]{DK}.
A series is \emph{characteristic} if its values belong to $\{0,1\}$.
Its support consists of the words of nonzero weight.
Write $\Reg(S)$ for the assertion that every recognizable characteristic series over every finite alphabet has regular support.
Conversely every regular language has a recognizable characteristic series over any nonzero $S$, by weighting the unique run of a deterministic automaton with ones and testing its final state.
For the zero semiring all supports are empty.

Droste and Kuske ask for a characterization of the semirings satisfying $\Reg(S)$ at the end of~\cite[\S9, author version, p.~134]{DK}.
The commutative case, attributed to Wang~\cite{Wang}, is recorded in~\cite[Theorem 9.4]{DK}.
Kirsten's theorem~\cite{Kirsten}, stated in~\cite[Theorem 9.6]{DK}, concerns the stronger requirement on the supports of \emph{all} recognizable series.
For example, over the integers the difference between the numbers of $a$'s and $b$'s is recognizable by adding $1$ or $-1$ in a second coordinate while keeping the first coordinate equal to one.
Its zero set intersects $a^*b^*$ in $\{a^nb^n:n\ge0\}$, so its support is not regular.
Sontag~\cite[Theorem 2.3 and Remark 2.4]{Sontag} gives a positive result for coefficients embeddable in a commutative ring and states that for any language there exists a ring over which its characteristic series is recognizable.
The question here fixes the coefficients first.

Theorem~\ref{ring} gives the ring dichotomy.
Theorem~\ref{semi} gives a structural answer over all semirings.
The two proofs share a construction.
A factorization of an identity matrix through fewer coordinates yields equality of two counters, and unique cuts turn equality into inequality without subtraction.

\section{The rank condition and a sharp state bound}

Say that $S$ satisfies the \emph{rank condition} if there are no $d\ge1$ and matrices
\[
 X\in S^{(d+1)\times d},\qquad Y\in S^{d\times(d+1)}
 \quad\text{with}\quad XY=I_{d+1}.
\]
For rings this is the unbounded generating number property of~\cite[Definition 2.1 and Remark 2.2]{UGN}.
Indeed a surjection from a free module onto a free module splits by lifting basis vectors. Any drop of more than one in the number of generators also gives such a factorization by restricting to $d+1$ coordinates.

\begin{theorem}\label{ring}
For a nonzero unital ring $R$ the following are equivalent.
\begin{enumerate}
\item $R$ satisfies the rank condition.
\item $\Reg(R)$ holds.
\item The characteristic series of $L_{=}=\{a^nb^n:n\ge0\}$ has no finite representation over $R$.
\end{enumerate}
Under these conditions a dimension $d$ representation of a characteristic series needs at most $2^d$ states in a minimal complete deterministic automaton for its support. Equality occurs over two letters for every $d\ge1$.
\end{theorem}

Over fields the classical Hankel criterion relates recognizability to finite rank~\cite[Proposition 3.1]{Fl}. We will use a rectangular factorization directly, without any dimension theory for submodules. For a language $L$ the row at $u$ of its Hankel matrix $H(u,v)=\one_L(uv)$ records the left quotient $u^{-1}L$.
Two prefixes reaching the same deterministic state have equal rows.
Conversely, equal rows remain equal after appending the same letter, so rows themselves form a deterministic automaton with start row $\eps$ and acceptance read in column $\eps$.
In particular the rows of $L_{=}$ at $a^n$ are pairwise distinct, as the columns $b^m$ show.

\begin{lemma}\label{columns}
Suppose $R$ satisfies the rank condition. If a matrix with entries in $\{0,1\}$ factors over $R$ through width $d$, at most $d$ columns distinguish all its distinct rows. Both index sets may be infinite.
\end{lemma}
\begin{proof}
Write the entries as $x_u y_v$ with inner dimension $d$.
While possible choose two rows agreeing on the previously chosen columns and differing on a new column $v_i$.
Take the difference $r_i$ of the corresponding $x$'s in the order giving
\[
 r_i y_{v_j}=0\ (j<i),\qquad r_i y_{v_i}=1 .
\]
After $d+1$ steps these products would form a unit upper triangular matrix of size $d+1$ factoring through width $d$.
The matrix is invertible, since its strictly upper triangular part is nilpotent.
Multiplying by the inverse on the left contradicts the rank condition.
\end{proof}

\begin{lemma}\label{counter}
Over any nonzero semiring failing the rank condition, $\one_{L_{=}}$ is recognizable.
\end{lemma}
\begin{proof}
Given $XY=I_{d+1}$ as above, set $X_j=X\oplus I_j$, $Y_j=Y\oplus I_j$ for $0\le j<d$.
Then $(X_{d-1}\cdots X_0)(Y_0\cdots Y_{d-1})=I_{2d}$.
Writing the factors as a block column and a block row gives square blocks with $P_iQ_j=\delta_{ij}I_d$ for $i,j\in\{1,2\}$.
Consequently
\[
 P_2 P_1^n Q_1^m Q_2=\delta_{nm}I_d.
\]
Cancel adjacent $P_1Q_1$ pairs. Any excess meets either $P_1Q_2$ or $P_2Q_1$.
Use the first row of $P_2$, the letter matrices $P_1,Q_1$ and the first column of $Q_2$.
Restrict to $a^*b^*$ by taking two copies of the states. The first $b$ moves to the second copy, both copies allow $b$ with its given matrix, and only the first allows $a$. Both use the same final column. All forbidden transitions have weight zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ring}]
Apply Lemma~\ref{columns} to $x_u=\lambda A_u$ and $y_v=A_v\gamma$.
The selected columns give at most $2^d$ rows, proving that (1) implies (2).
The distinct rows exhibited above show that (2) implies (3), and (3) implies (1) by Lemma~\ref{counter}.
For sharpness start with the all-ones row. One letter rotates the coordinates and the other erases the first coordinate. Read the first coordinate as output.
Conjugating the erasure by rotations erases any chosen coordinate. All binary rows are reachable and rotations distinguish them.
\end{proof}

\section{A test of the hypotheses}

A unital homomorphism into any nonzero ring satisfying the rank condition transfers the state bound to the source semiring. Apply it entrywise. The two possible answers remain distinct. This also gives the commutative ring case by passage to a residue field. For commutative semirings that are not rings, Wang's Boolean character (see~\cite[Lemma 9.3]{DK}) instead gives a nondeterministic automaton on $d$ states and the same bound by determinization.

At the other extreme, fix a field $k$ and a vector space $V$ with a countably infinite basis. Let $B=\operatorname{End}_k(V)$ with multiplication by composition. For any finite alphabet $A$ index a basis by pairs $(w,n)\in A^*\times\N$. For any language $L$, define linear maps on these basis vectors by
\[
 U_a(v_{w,n})=v_{aw,n}.
\]
To retain the original vector while recording a word, use a second index. Fix a bijection $h:A^*\times\N\to\N$ and put
\[
 J(v_{w,n})=v_{\eps,h(w,n)},\qquad
 F(v_{u,h(w,n)})=\one_L(u)v_{w,n}.
\]
Then $F U_{a_1}\cdots U_{a_r}J=\one_L(a_1\cdots a_r)1_B$.
Thus one fixed ring works in dimension one for every language. The two independent end maps matter. In the presentation printed in~\cite[Remark 2.4]{Sontag}, the same variable $y$ occurs on both sides of each word. Taken literally for $L=\{\eps,aa\}$, the relations give $y^2=1$ and $yay=0$, hence $a=0$, contradicting $yaay=1$ in a nonzero ring. The construction above establishes the existence assertion independently. Compare also the universal semiring in~\cite[Theorem 9.8]{DK}.

Now $k\times B$ satisfies the rank condition by projection to $k$. Pair the preceding representation for $L_{=}$ with a zero representation over $k$. The outputs are just $(0,0)$ and $(0,1_B)$, with nonregular support. Even two values need care. If their difference is a unit, the proof of Lemma~\ref{columns} still works after normalizing each difference row by left multiplication with its diagonal inverse.

\section{The obstruction over a semiring}

Call a multiplicative submonoid $M\subseteq\Mat_d(S)$ \emph{admissible} if it is finitely generated, contains $0$ and $e=E_{11}$, and satisfies $eMe=\{0,e\}$. This last restriction applies to all products, including ones of unbounded length.
For each of the four binary relations \(R\) given by \(=,\ne,\le,\ge\) on the positive integers, let \(T_R\) consist of zero and symbols \(z_{ij}\) for all positive \(i,j\). Zero is absorbing and
\[
 z_{ij}z_{k\ell}=\begin{cases}
 z_{i\ell} & j\,R\,k,\\
 0 & \text{otherwise}.
 \end{cases}
\]
These are Rees matrix semigroups over the trivial group with a zero, in the terminology of the Rees construction~\cite{Rees}. The sandwich matrices have distinct nonempty rows and distinct nonempty columns.

\newpage
\begin{theorem}\label{semi}
For a nonzero unital semiring $S$, the following are equivalent.
\begin{enumerate}
\item $\Reg(S)$ holds.
\item In every admissible $M$ of every finite size, a finite monoid quotient separates $e$ from $0$.
\item For every such $M$, the ideal $MeM$ contains no zero-preserving subsemigroup copy of $T_{\ne}$.
\end{enumerate}
\end{theorem}

Only the pair $0,e$ needs to be separated. In comparison, Kirsten's criterion for arbitrary supports requires a finite semiring image reflecting zero on each finitely generated subsemiring. Condition (3) uses only multiplication after the matrices have been formed. It is a structural criterion and gives no general decision algorithm.

\subsection{Encoding the output}
\begin{proof}[Proof of \textup{(1)} $\Leftrightarrow$ \textup{(2)}]
Assume (1). For an admissible monoid \(M\), map a finite alphabet onto its list of generators and write \(p:A^*\twoheadrightarrow M\) for the induced map. The top left entry of \(p(w)\) is a characteristic series, equal to one just when \(e p(w)e=e\). If its support is regular, its syntactic monoid is finite. Indeed, equality of transformations of the states of a finite deterministic automaton implies equality in all two-sided contexts, which is syntactic equivalence. The syntactic map factors through \(p\), since \(p\)-equal words have the same behavior in every context. The resulting finite quotient distinguishes \(0,e\) even in the empty context.

Conversely assume (2), and let a characteristic series be given by a row \(\lambda\), matrices \(A_a\) of size \(n\) and a column \(\gamma\), giving value \(\lambda A_w\gamma\). In size \(1+n\) take the submonoid generated by \(0,e\) and
\[
 B=\begin{pmatrix}0&\lambda\\0&0\end{pmatrix},
 \qquad D_a=\begin{pmatrix}0&0\\0&A_a\end{pmatrix},
 \qquad H=\begin{pmatrix}0&0\\\gamma&0\end{pmatrix}.
\]
Write $D_w$ for the product of the letter matrices $D_a$, with $D_\eps=I_{1+n}$. A product from the first block back to that block consists of \(e\)'s and excursions \(B D_w H\), or has zero first entry because some consecutive block indices do not match. The empty product contributes the identity. Each excursion has scalar \(\lambda A_w\gamma\) in \(\{0,1\}\), including the empty word. Hence \(eMe=\{0,e\}\). A finite quotient separating the two values recognizes the original language by testing the image of \(B D_w H\). Matrix multiplication is in reading order and no coefficients have been interchanged.

\end{proof}

\subsection{What can be found in a single ideal?}
The use of distinct rows is related to Golubov's work on finite approximation of completely $0$-simple semigroups~\cite{Golubov}. See~\cite[Theorem 3.7]{Gray} for a related criterion using sandwich matrices without zero entries. Here the ambient monoid can be arbitrary and the conclusion concerns one pair of elements. We give the argument in full.

\begin{lemma}\label{patterns}
Let $M$ be a monoid with zero and $e$ a nonzero idempotent satisfying $eMe=\{0,e\}$. The following are equivalent.
\begin{enumerate}
\item No finite quotient separates $0,e$.
\item For some $R$ among $=,\ne,\le,\ge$ there are $p_i\in eM$ and $q_j\in Me$ with $p_iq_j=\one_{i\,R\,j}e$ for all positive $i,j$, where a false test denotes zero.
\item $MeM$ contains a zero-preserving copy of one of the four $T_R$.
\end{enumerate}
\end{lemma}
\begin{proof}
Color \((m,n)\in M^2\) by whether \(emne=e\). If there are only finitely many rows, right multiplication acts on the row set, since equality of rows at \(m,m'\) implies equality at \(ma,m'a\) by testing on \(an\). Using transformations in right-action order gives a homomorphism to a finite monoid. Applying this action to the row of the unit distinguishes \(e\) from zero. Thus if separation fails there are infinitely many distinct rows.

Inductively choose two rows \(a_i,b_i\) agreeing at all earlier selected columns and a column \(c_i\) distinguishing them. This is possible since finitely many binary tests cannot separate infinitely many rows. Thin the sequence so the diagonal pair of colors is constant. Apply the infinite Ramsey theorem~\cite{Ramsey} to pairs \(i<j\) colored by the four values of the two rows at \(i\) against \(c_j\) and the two rows at \(j\) against \(c_i\). Indeed, repeatedly choose one index and an infinite tail on which its pair color is constant, then retain an infinite subsequence of the chosen indices with the same outgoing color. Along the resulting infinite subsequence the entries strictly below the diagonal agree for the two row choices and have constant color. Choose throughout the row \(m_i\) from \(a_i,b_i\) whose diagonal value is different from that lower color. The upper color is constant as well. Thus \(em_ic_je=e\) has pattern \(=\), \(\ne\), \(\le\), or \(>\). In the last case take rows indexed by \(2i\) and columns indexed by \(2j-1\), so the pattern becomes \(\ge\). Relabel columns \(n_j\).

Put \(p_i=em_i\) and \(q_j=n_je\). Then \(p_iq_j\) is \(e\) when \(i\,R\,j\), and zero otherwise. This proves the second assertion. For any such families the assignment \(z_{ij}\mapsto q_i p_j\) has the required multiplication in \(MeM\). Testing with \(p_r\) on the left and \(q_s\) on the right gives \(e\) exactly on the rectangle \(\{r:r\,R\,i\}\times\{s:j\,R\,s\}\). The rectangles are nonempty and distinct, proving injectivity.

Conversely, in a zero-preserving copy of \(T_R\), any homomorphism to a finite monoid identifies some \(z_{ij},z_{i'j}\) with \(i\ne i'\). Multiplying on the left by \(z_{pr}\) for an \(r\) distinguishing columns \(i,i'\) gives the image of \(z_{pj}\) equal to the image of zero. All nonzero elements then have that image, by multiplying on both sides and using nonempty rows and columns. Pick \(i,j\) with \(j\,R\,i\) so that \(z=z_{ij}\) is a nonzero idempotent. As \(z=uev\) in \(MeM\), the equation \(z^2=z\ne0\) forces \(evue=e\). Thus \((ev)z(ue)=e\) and the map identifies \(e\) with zero.

\end{proof}

\subsection{Why inequality suffices}
\begin{proof}[Completion of the proof of Theorem~\ref{semi}]
Lemma~\ref{patterns} gives (2) $\Rightarrow$ (3). For the converse suppose (2) fails in size $d$. Use the families of Lemma~\ref{patterns} and take the first row $x_i$ of $p_i$ and first column $y_j$ of $q_j$. Thus $x_i y_j=\mathbf 1_{i\,R\,j}$. If the relation is \(\ne\) the proof is finished. For equality the first $d+1$ rows and columns already give $I_{d+1}$ through width $d$, violating the rank condition. For either order relation fix \(N>d^2\) and index new row and column coordinates by pairs \(1\le a,b\le d\). Define
\[
 X_{i,(a,b)}=x_i(a)x_{N+1-i}(b),\qquad
 Y_{(a,b),j}=y_{N+1-j}(b)y_j(a),\qquad 1\le i,j\le N.
\]
First sum over \(b\). The middle factor is zero or one, so the remaining sum gives one exactly when both \(i\,R\,j\) and \(N+1-i\,R\,N+1-j\) hold. Thus \(XY=I_N\), violating the rank condition already with \(N=d^2+1\). The reversed order of the column factors makes the argument valid in a noncommutative semiring.

It remains to turn a failure of the rank condition into a copy of \(T_{\ne}\). The construction from a rectangular factorization of the identity in Lemma~\ref{counter} uses no subtraction, so we have a realization of the characteristic series \(f\) of \(\{a^n b^n:n\ge0\}\). Use the series
\[
 g = \mathbf1_{a^+} f + f\mathbf1_{b^+},
\]
where products are Cauchy products. To see closure under this product directly, for two representations \((\lambda,A_a,\gamma)\), \((\rho,B_a,\eta)\) take the initial row \((\lambda,\lambda\gamma\rho)\), letter matrix
\(\left(\begin{smallmatrix}A_a&A_a\gamma\rho\\0&B_a\end{smallmatrix}\right)\)
and terminal column \(\left(\begin{smallmatrix}0\\\eta\end{smallmatrix}\right)\). The upper-right block chooses the last letter of a nonempty prefix, and the second initial block covers the empty prefix. Componentwise direct sums implement addition. When $i>j$ the first summand cuts after $i-j$ letters, while for $i<j$ the second cuts before the final $j-i$ letters. There is exactly one successful cut for \(a^i b^j\) if \(i\ne j\), and none for equality or other word forms. Consequently \(g\) is characteristic without any idempotence assumption. Applying the block construction to a representation of $g$ gives a possibly different monoid. Its Boolean corner has \(p_i=B D_{a^i}\) and \(q_j=D_{b^j}H\) with \(p_i q_j=e\) exactly for \(i\ne j\) and zero otherwise. The earlier injection realizes \(T_{\ne}\) as claimed. 
\end{proof}

\subsection{An example where the monoid must change}
Take $S=\operatorname{End}_k(V)$ as above, and use two copies of $V$ with bases $(v_m)_{m\ge0}$ and $(w_{i,n})_{i,n\ge0}$ respectively. On the second copy let $U$ increase $i$ by one and let $D$ decrease it by one, killing $w_{0,n}$. Define $Jv_m=w_{0,m}$ and $Kw_{i,n}=\delta_{i0}v_n$. In $\Mat_2(S)$ take the monoid generated by $0,e$ and
\[
 B=\begin{pmatrix}0&K\\0&0\end{pmatrix},\quad
 H=\begin{pmatrix}0&0\\J&0\end{pmatrix},\quad
 D_a=\operatorname{diag}(0,D),\quad D_b=\operatorname{diag}(0,U).
\]
Every excursion returns either the identity or zero since the shifts preserve $n$ and act identically for every $n$. Hence the monoid is admissible. Since $B D_a^i D_b^j H=\delta_{ij}e$, Lemma~\ref{patterns} rules out separation. But every product acts as a partial injection of the combined basis, sending undefined inputs to zero. Any idempotent partial injection fixes its domain by injectivity. Thus all idempotents commute, excluding $T_{\ne}$, in which the idempotents $z_{12}$ and $z_{13}$ multiply to $z_{13}$ and $z_{12}$ in opposite orders.

\begin{corollary}
In the definition of $\Reg(S)$ it suffices to test a binary alphabet.
\end{corollary}
\begin{proof}
For the binary reduction choose a positive fixed-length code into binary strings for the finitely many letters and take states consisting of a matrix index and an unfinished code prefix. Incomplete blocks advance with identity weights. A completed block applies its letter matrix and returns to the empty prefix. Invalid blocks have no transitions. Initial and terminal weights are supported on the empty prefix. The resulting series is the characteristic series of the coded language, so its regularity implies the original regularity by inverse image.

\end{proof}

The obstruction has a direct interpretation. In the inequality table each prefix has one exceptional continuation among the chosen columns. Remembering which continuation is exceptional requires infinitely many distinct states. The proof extracts such a table, possibly in a new representation, from any failure of regularity. It need not identify a regular coding of the indices inside the original language.

\section*{Provenance and verification}
This manuscript and its mathematical arguments were generated with OpenAI Codex (GPT-6), drawing on earlier AI-generated working notes from the same project. An earlier AI summary appeared on the duaLab forum~\cite{Forum}. The requester selected the two results for a standalone paper. No human authorship, human understanding or human verification is claimed. The proofs here have not been checked by a proof assistant. The references locate the question and related results. No claim of priority is made.

\end{document}